\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb,amsthm,booktabs}
\usepackage{xcolor,fancyhdr}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\ind}{\mathbf1}
\newcommand{\dK}{d_{\mathrm K}}
\newcommand{\Nlaw}{\mathcal N(0,1)}
\newcommand{\sd}{\operatorname{sd}}

\numberwithin{equation}{section}
\title{Indicator switching for Poissonized pair coverage}
\author{Christopher D. Long}
\date{December 3, 2026}
\begin{document}
\maketitle
\begin{abstract}
For arbitrary overlapping Poisson pair batches and arbitrary integer thresholds, a monotone switch
of a single coverage indicator gives a variance identity and an aggregate quadratic displacement
bound $3W V$. This bound includes the fluctuations of every affected neighbor.
It decreases to $2WV$ on triangle-free graphs. A separate expansion gives
$|\kappa_3(Y)|\le4WV$ on the full class. We prove the threshold-uniform Kolmogorov bound
$CW/\sqrt V$ on arbitrary unions of stars, allowing heterogeneous component sizes,
variances and thresholds. Recursive vertex separators extend the optimal rate to
bounded tree-depth and give $C(k+1)W\log(2+V/W^2)/\sqrt V$ on graphs of
treewidth $k$, uniformly in all thresholds. A signed expansion of moments
then proves a threshold-uniform CLT on every pair graph whenever $V/W^2$
diverges, with error $C\sqrt{\log(2+L)/L}$ for $L=\log(e+V/W^2)$.
The optimal Kolmogorov
rate on unrestricted graphs remains open.
\end{abstract}

\section{Setting and statements}
Independent clocks count the occurrences of each singleton and each unordered pair by a fixed
time, with Poisson laws of finite total mean. The graph consists of the positive-mean pair clocks.
Let $N_i$ be the total of clocks touching vertex $i$, $I_i=\ind_{\{N_i\ge r_i\}}$ for arbitrary
$r_i\in\{1,2,\ldots\}$, $p_i=\E I_i$, $v_i=p_i(1-p_i)$, $X_i=h_i(I_i-p_i)$,
$Y=\sum_i h_i I_i$, and $V=\Var Y>0$. Weights are nonnegative and their total on each
positive-mean batch is at most $W$. Inactive species can be deleted. Let $v_0=\sum_i\E X_i^2$.
Increasing functions of independent clocks are positively associated, so $v_0\le V$.
The elementary product association inequality follows by conditioning and the one-coordinate
identity $2\Cov(f(X),g(X))=\E[(f(X)-f(X'))(g(X)-g(X'))]$.

\begin{theorem}\label{t:cost}
There is a monotone coupling of $Y_i^+,Y_i^-$ having the laws of $Y$ given
$I_i=1,0$, respectively. With $D_i=Y_i^+-Y_i^-$, the same coupling satisfies
\begin{align}
 \Cov(Y,f(Y))&=\sum_i h_i v_i\E[f(Y_i^+)-f(Y_i^-)],\qquad
 V=\sum_i h_i v_i\E D_i,\label{e:identity}\\
 \sum_i h_i v_i\E D_i^2&\le \tfrac32 W(V+v_0)\le3WV.\label{e:cost}
\end{align}
For triangle-free graphs the right side of \eqref{e:cost} improves to $W(3V+v_0)/2$.
Vertices with $v_i=0$ can be omitted. The covariance identity holds, in particular, for
bounded Lipschitz tests and for the identity function.
\end{theorem}
A hub of threshold $n$ attached to $n$ unit-rate first-discovery leaves can move order
$\sqrt n$ leaves in conditional expectation (see the preceding manuscript \cite{previous}).
Equation \eqref{e:cost} bounds the sum of the actual second moments in just this regime.
It gives the correct dimensional order: disjoint equal-weight singleton indicators have
$\sum h_i v_i\E D_i^2=WV$ when their weights are $W$.

\begin{theorem}\label{t:block}
Suppose the pair graph is a disjoint union of stars. Then
\[
 \dK\big((Y-\E Y)/\sqrt V,\Nlaw\big)\le\min(1,CW/\sqrt V)
\]
with an absolute constant, uniformly over thresholds, rates, and the number and sizes of
the stars. More generally, suppose that within each connected component, deleting a set
of species of total weight at most $H$ leaves independent indicators within that component.
Then the bound holds with $C\max(W,H)/\sqrt V$.
\end{theorem}
Deleting a separate hub in every component may require unbounded total weight over the
whole graph. Theorem~\ref{t:block} covers this case even when each star has a different law.

\section{A direct coupling and its quadratic cost}
Let $K,K'$ be independent Poisson variables of mean $\lambda_i=\E N_i$, independent of the
nonincident clocks and of a common iid sequence of marks. Each mark selects an incident clock
with probability proportional to its mean. In the first environment use the first $K$ marks,
and in the second use the first $K'$ marks. All nonincident clocks agree. Each environment
has the original law. Conditional on $K\ge r_i>K'$ these are the two required conditional
environments. Write $s_i=|\ind_{\{K\ge r_i\}}-\ind_{\{K'\ge r_i\}}|$ and $L_j$ for the
absolute change of $X_j$, for $j\sim i$. Changes of all the vertex indicators have the same
sign as $K-K'$. With $L=h_i s_i+\sum_{j\sim i}L_j$ we have
\begin{equation}\label{e:sym}
 v_i\E D_i^m=\tfrac12\E[s_i L^m],\qquad m=1,2.
\end{equation}
Splitting $\Cov(I_i,f(Y))$ into its two conditional means proves \eqref{e:identity}.

We use two elementary projections of $X_j$. For an edge $ij$ with count $Z_{ij}$ let
$g_{j;i}(x)=\E[X_j\mid Z_{ij}=x]$. For two distinct edges at $j$ put
\[
 w_{j;ik}(x,u)=\E[X_j\mid Z_{ij}=x,Z_{jk}=u]-g_{j;i}(x)-g_{j;k}(u).
\]
Each $w$ has mean zero when averaged in either argument. Independence makes all distinct
first-order and unordered second-order projections at $j$ pairwise orthogonal; their
inner products with $X_j$ are their squared norms. In particular,
\begin{equation}\label{e:bessel}
 \sum_i\|g_{j;i}\|_2^2+\sum_{\{i,k\}}\|w_{j;ik}\|_2^2\le\E X_j^2 .
\end{equation}
Singleton clocks and higher projections can be left out of this inequality.

\begin{proof}[Proof of Theorem~\ref{t:cost}]
In $s_iL^2$ first take the squared self term, the self--neighbor terms and the squared
neighbor terms. Since $L_j^2=h_j L_j$ and $\E[s_i L_j]/2=\Cov(I_i,X_j)$ by monotonicity,
their total after summation with weight $h_i/2$ is
\[
 \sum_i h_i\Var X_i+\sum_i\sum_{j\sim i}(2h_i+h_j)\Cov(X_i,X_j)
 \le W v_0+\tfrac32 W(V-v_0).
\]
Indeed each unordered edge has coefficient $3(h_i+h_j)\le3W$, and all nonedge
covariances vanish. For distinct neighbors let $dX_j$ be the signed difference of $X_j$ in the two
environments. Then $L_jL_k=dX_jdX_k\ge0$, so $s_i$ can be discarded when taking an upper
bound on their total.

Condition on the two totals and the mark list. If $j,k$ share no edge, the external
clocks in $X_j$ and $X_k$ are disjoint, and the conditional product expectation is
$dg_{j;i}\,dg_{k;i}$. Here $d$ takes the difference between the two values of the
$ij$ or $ik$ count. If $jk$ is an edge, condition also on its count. The only extra
term after integrating that count is
\[
 \E_{Z_{jk}}[(d w_{j;ik})(d w_{k;ij})].
\]
In fact the $g_{j;k}(Z_{jk})$ part cancels on differencing, and the $dw$ terms have
zero mean in $Z_{jk}$. No other external clock can touch both $j$ and $k$.

For the first-order terms the sum over distinct $j,k$ is at most
$\E(\sum_j dg_{j;i})^2$. In each one of the two environments the edge counts out of
$i$ are independent Poisson by splitting. Moreover, conditional on the common marks, the two evaluations are iid as
functions of $K,K'$. Thus the expectation of their squared difference is twice the
expected conditional variance, at most $2\sum_j\|g_{j;i}\|_2^2$.
Including $h_i/2$ gives the first-order budget $W\sum_{j,i}\|g_{j;i}\|_2^2$.

For each ordered triangle the additional expectation is bounded in absolute value by
$2\|w_{j;ik}\|_2\|w_{k;ij}\|_2$. Indeed, conditioning on the common marks and
the $jk$ clock again gives two iid evaluations for each squared difference.
Use Cauchy--Schwarz, $2ab\le a^2+b^2$, and $h_i\le W$. In the ordered triples
a second-order projection with specified center $j$ and unordered neighbors
$\{i,k\}$ occurs twice in the sum of $\|w_{j;ik}\|_2^2$. With the $1/2$ in
\eqref{e:sym} the second-order budget is at most
$2W\sum_j\sum_{\{i,k\}}\|w_{j;ik}\|_2^2$.
By \eqref{e:bessel} the two budgets together are at most $2Wv_0$, or $Wv_0$ in
a triangle-free graph. Adding the self and repeated terms proves the constants.
For countable species, restrict to finite species sets. The switches can be realized
by projecting the same marks (an edge leaving the set becomes a singleton). Each
retained conditional displacement increases along an exhaustion. Monotone convergence,
and domination of $Y$ by $W$ times the total Poisson clock count for the variance
limit, complete the proof of the cost estimates. The identity for bounded
$f$ also follows by summing $h_i\Cov(I_i,f(Y))$ directly since
$\sum_i h_i p_i=\E Y<\infty$. For $f(y)=y$, use monotone convergence
of the nonnegative weighted covariances and $L^2$ convergence of the partial sums.
\end{proof}

\paragraph{The mean displacement has a separate bound.}
For all real $c_i$ the product-space martingale differences obtained by revealing a
clock touch at most two indicators. Cauchy--Schwarz and orthogonality give
$\Var(\sum_i c_i (I_i-p_i)/\sqrt{v_i})\le2\sum_i c_i^2$.
Duality gives $\sum_i\Cov(I_i,Y)^2/v_i\le2V$. Thus
$\sum_i h_i v_i(\E D_i)^2\le2WV$ directly from the conditional means.
The second-order projections in Theorem~\ref{t:cost} control what Jensen's inequality
alone leaves open.

\section{The cubic cumulant on arbitrary pair graphs}
\begin{theorem}\label{t:cubic}
For all pair graphs and arbitrary thresholds, $|\kappa_3(Y)|\le4WV$.
\end{theorem}
\begin{proof}
Expand $\E(\sum_i X_i)^3$. The equal-index terms cost at most $Wv_0$.
The terms with exactly two equal indices cost at most $\tfrac32 W(V-v_0)$ because
$\E X_i^2X_j=h_i(1-2p_i)\Cov(X_i,X_j)$, each unordered adjacent pair has total weight $h_i+h_j\le W$, and the covariances are nonnegative.

For three distinct vertices integrate out every clock except edges among the
three. Each conditioned vertex factor is the sum of its available first-order
projections and, if both adjacent edges occur, its second-order projection.
A term in the product integrates to zero if an edge used at one endpoint has
no factor at the other. The remaining possibilities are a path of two used edges
and a triangle of three used edges. For a path with center $j$, the expectation is
$\E[X_jg_{i;j}g_{k;j}]$; replacing the projected center by $X_j$ here is exact.
For fixed $j$ and ordered distinct ends, the bracket below has mean zero. Subtract the midpoint of the range of $X_j$ to obtain the bound
\[
 \tfrac12 W\E\left|(\sum_i g_{i;j})^2-\sum_i g_{i;j}^2\right|
 \le W\sum_i\E g_{i;j}^2 .
\]
There are three choices of position for the center in the ordered expansion.
The total path contribution is at most $3W\sum_{j,i}\|g_{i;j}\|_2^2$.

Integration over the three triangle edges gives
$|\E w_i w_j w_k|\le\|w_i\|_2\|w_j\|_2\|w_k\|_2$.
This follows by Cauchy--Schwarz in the edge shared by the first two factors
and then in the other two edges. Bound the product by the mean of the three cubed
norms. Each norm is at most $\|X_i\|_2\le W$ at its own vertex.
Summing over ordered triples costs at most $2W\sum_j\sum_{\{i,k\}}\|w_{j;ik}\|_2^2$. By \eqref{e:bessel} paths and triangles together cost at most $3Wv_0$.
Combining gives $4Wv_0+\tfrac32W(V-v_0)\le4WV$. Countable exhaustion is valid in $L^3$.
\end{proof}
The fourth cumulant need not be $O(W^2V)$ even on a star \cite{previous}.
Theorem~\ref{t:cubic} identifies a genuine change between orders three and four.

\section{Composition of independent star components}\label{sec:blocks}
We prove Theorem~\ref{t:block} as a stability result for independent components.
Write their centered contributions as $Z_b=S_b+R_b$, with $S_b$ the sum of the
independent centered weighted indicators left after deletion, and $R_b$ the
centered weight of the deleted indicators. Put $a=\max(W,H)$, $u_b=\Var Z_b$,
$s_b^2=\Var S_b$, and $\sigma^2=\sum_b u_b$. We have $|R_b|\le a$,
$s_b^2,\E R_b^2\le u_b$ by association, and independence between components.
The proof only needs these conditions and centered Bernoulli summands of range at most $a$.
We use $C$ for numerical constants which may change between inequalities.

\paragraph{One component.}
Expansion of the fourth power of an independent centered sum gives
$\E S_b^4\le3s_b^4+a^2s_b^2$; also $\E R_b^4\le a^2u_b$. Hence
\begin{equation}\label{e:moments}
 \E Z_b^4\le C(u_b^2+a^2u_b),\qquad \E|Z_b|^3\le C(\sqrt{u_b}+a)u_b .
\end{equation}
Its Kolmogorov error against a centered Gaussian of variance $u_b>0$ is at most
$Ca/\sqrt{u_b}$. Indeed if $\sqrt{u_b}\ge2a$, then
$|s_b-\sqrt{u_b}|\le a$, and independent Berry--Esseen for $S_b$ costs at most
$Ca/s_b$. The cdf sandwich from $|R_b|\le a$ then costs at most
$Ca/s_b$ for normal shifts and $C|\log(s_b/\sqrt{u_b})|$ for rescaling.
For $\sqrt{u_b}<2a$ use one.

There is also a smooth bound for $G_b\sim N(0,u_b)$:
\begin{equation}\label{e:smooth}
 |\E g(Z_b)-\E g(G_b)|\le Ca u_b\|g'''\|_\infty .
\end{equation}
Normalize $\|g'''\|_\infty=1$ and subtract the Taylor polynomial through degree two
at the origin; $Z_b,G_b$ have matching first two moments. Then $|g'(x)|\le x^2/2$.
Replacing $S_b+R_b$ by $S_b$ costs at most $Ca\E(S_b^2+R_b^2)\le Ca u_b$.
Replace each Bernoulli summand of $S_b$ by a centered Gaussian of the same variance.
Taylor expansion conditional on the other terms costs at most $Ca$ times the
summand variance. Finally couple $s_bG$ and $\sqrt{u_b}G$ by the same standard
normal $G$. Their scale difference is at most $a$, giving another $Ca u_b$ by the
derivative bound. This proves \eqref{e:smooth}.

\paragraph{Interval concentration for a subcollection.}
For $Q(X,l)=\sup_x\Prb(x\le X\le x+l)$ and a nonconstant sum $Z_J=\sum_{b\in J}Z_b$,
\begin{equation}\label{e:concentration}
 Q(Z_J,l)\le C(l+a)/\sqrt{\sum_{b\in J}u_b},\qquad l\ge0.
\end{equation}
Here we use the Miroshnikov--Rogozin inequality \cite{MR} in the form of
\cite[(1.2)--(1.3)]{BC}: for independent $Z_b$ and $L\ge a$ its upper bound is
$CL[\sum_{b\in J}m_b Q(Z_b,a)^{-2}]^{-1/2}$, where
$m_b=\E\min(|Z_b-Z_b'|,a)^2$ and $Z_b'$ is an independent copy.
To see that each contribution dominates $c u_b$, write $D=Z_b-Z_b'$.
Cauchy--Schwarz gives
$(2u_b)^2\le m_b\E(D^2+D^4/a^2)$ by factoring $D^2$ with $\min(|D|,a)$.
Equation \eqref{e:moments} yields $m_b\ge c u_b a^2/(a^2+u_b)$.
The one-component cdf estimate and the Gaussian density bound give
$Q(Z_b,a)\le\min(1,Ca/\sqrt{u_b})$, proving the assertion. Take $L=\max(l,a)$.

\begin{proof}[Proof of Theorem~\ref{t:block}]
Rescale so that $\sigma=1$ and henceforth let $a$ denote the rescaled bound.
It suffices to consider $a\le1$. If some $u_b>1/2$, replace that component by $G_b$.
By convolution contraction this costs $Ca$ in Kolmogorov distance. Its Gaussian
cdf smooths the test for all remaining components; the third derivative with respect
to their sum is bounded by $C u_b^{-3/2}\le C$. Successive applications of
\eqref{e:smooth} replace them by matching independent Gaussians at total cost
$Ca\sum_{j\ne b}u_j\le Ca$.

Otherwise put $U=\sum_b Z_b$ and $O_b=U-Z_b$.
The independent outside sum $O_b$ has variance at least $1/2$ for every $b$.
Thus \eqref{e:concentration} gives $Q(O_b,l),Q(U,l)\le C(l+a)$, the former also
conditional on the entire component $b$. For the normal Stein solution $f=f_x$ use
$|f|\le2$, $|f'|\le1$, and
\begin{equation}\label{e:steinvariation}
 |f'(y)-f'(u)|\le (2+|u|)|y-u|+
 \ind_{\{x\text{ lies between }u\text{ and }y\}} .
\end{equation}
This follows from $f'(u)=uf(u)+\ind_{\{u\le x\}}-\Phi(x)$, with the left
derivative at $x$.

Decompose the contribution of component $b$ to $\E U f(U)$ into
\begin{align*}
 &\E[S_b f(O_b+S_b)],\\
 &\E[S_b(f(U)-f(U-R_b))],\\
 &\E[R_b(f(U)-f(O_b))].
\end{align*}
Their sum is exact because $R_b$ is centered and independent of $O_b$.
For the first term write $S_b=\sum_j L_j$, $L_j=h_j(B_j-p_j)$ with independent
Bernoulli $B_j$. The two-point identity
\[
 \E[L_j f(O_b+S_b)]
 =\Var(L_j)\E f'(O_b+S_b-L_j+h_j(T-p_j))
\]
uses an independent uniform $T$ on $[0,1]$. The argument differs from $U$ by at
most $2a$. Equation \eqref{e:steinvariation}, $\E|U|\le1$ and $Q(U,4a)\le Ca$
therefore replace the first term by $s_b^2\E f'(U)$ with error $Ca s_b^2$.

In the second term integrate $f'$ along the segment of length $|R_b|$. Replacing
that derivative by $f'(U)$ gives $\E[S_bR_b f'(U)]$ with error at most $Ca u_b$.
For the smooth part of \eqref{e:steinvariation}, use $\E|S_bR_b|\le u_b$,
$\E|O_b|\le1$, and $\E|S_bR_bZ_b|\le a u_b$.
For the jump condition on block $b$: the interval for $O_b$ has length at most $a$
and probability at most $Ca$.

In the third term the segment has length $|Z_b|$. Its approximation by
$\E[R_b Z_b f'(U)]$ also costs at most $Ca u_b$. Indeed the smooth part costs at
most $\E[|R_b|Z_b^2(2+|O_b|+|Z_b|)]\le Ca u_b$ by independence and
\eqref{e:moments}. Conditional on this block the jump probability is at most
$C(|Z_b|+a)$, so its contribution is bounded by
$C\E[|R_bZ_b|(|Z_b|+a)]\le Ca u_b$.

The resulting multiplier of $f'(U)$ is
$M=\sum_b(s_b^2+S_bR_b+R_bZ_b)$. Its mean is $\sum_b u_b=1$.
Independence of the blocks and $|R_b|\le a$ give
$\Var M\le a^2\sum_b\E(S_b+Z_b)^2\le4a^2$.
Since $|f'|\le1$, this error and the three summed errors give
$|\E[f'(U)-Uf(U)]|\le Ca$. Taking the supremum over $x$ and undoing the
normalization proves the claim. Finite vertex exhaustion preserves the decomposition
by intersecting each deleted set with the retained species, using the original
independent component groups. Domination by the total Poisson count gives the
countable extension.
\end{proof}

\section{Recursive separators and threshold-uniform approximation}\label{sec:separators}

For a set of retained vertices $U$ put $m(U)=\sum_{i\in U}h_i^2v_i$.
Deleting vertices means omitting their score terms. The clocks themselves
are retained with their original laws. In particular an edge from a
deleted vertex to a retained one becomes a singleton clock for the latter.

Fix $a\ge W$. Start with the connected components as separate roots.
At each nonterminal node $U$, remove a vertex set of total weight $b_U$
and take the connected components left inside $U$ as its children.
A node can be terminal when $m(U)\le a^2$. Let $A$ bound the sum of
the removal weights on each root-to-terminal path, including any final
removal that leaves an empty graph. For a finite graph the construction
ends after finitely many removals. The allowance for terminal components
of small variance can be omitted by continuing down to the empty graph.

\begin{theorem}[Recursive separators]\label{t:separators}
In the pair model with the preceding decomposition,
\[
 \dK\big((Y-\E Y)/\sqrt V,\Nlaw\big)
 \le \min\{1,C(a+A)/\sqrt V\}
\]
with an absolute constant. In particular, if the graph has tree-depth
$d$, one may take $a=W$, $A\le dW$. If it has treewidth $k$, then
\[
 \dK\big((Y-\E Y)/\sqrt V,\Nlaw\big)
 \le \min\!\left\{1,\frac{C(k+1)W}{\sqrt V}
                   \log(2+V/W^2)\right\}.
\]
Both bounds allow unbounded degrees and heterogeneous thresholds.
\end{theorem}

For example, join a root to $n$ intermediate vertices and give each
intermediate vertex $n$ private leaves, all of unit weight. Deleting
the root leaves $n$ stars, and deleting one center in each star leaves
isolated vertices. The path budget is at most three, although a matching
of $n$ center--leaf edges forces vertex-cover weight at least $n$ in
the original component. On all forests the treewidth bound gives a CLT
as soon as $V/W^2\to\infty$, without any threshold restriction. Its
logarithmic factor for unrestricted forest depth remains open.

\begin{cor}[Bounded hyperedge size]\label{c:hyperseparators}
For independent Poisson clocks of finite total mean with at most $B$
species per batch, join two species whenever they share a positive-rate
batch. Apply the same decomposition to this graph. Both conclusions of
Theorem~\ref{t:separators} hold with a constant $C_B$ depending only
on $B$. The weights are nonnegative and sum to at most $W$ on each batch.
\end{cor}

\paragraph{Variance and moments on every retained set.}
We prove the statements together, taking $B=2$ in the theorem.
For the centered score $Z$ on $U$, write $s^2=\Var Z$ and $m=m(U)$.
Association gives $m\le s^2$. The product-space H\"older inequality
of Finner~\cite{Finner} gives
$\E e^{\theta Z}\le\prod_{i\in U}(\E e^{B\theta X_i})^{1/B}$,
since each independent clock appears in at most $B$ factors. Comparing
quadratic coefficients gives $s^2\le Bm$. For $|B\theta|W\le1$,
Taylor's formula and centering give
$\log\E e^{\theta Z}\le C B\theta^2m$. Applying this to both signs
at $\theta=1/(B\max(W,s))$ and using
$\cosh(x)-1\ge x^4/24$ gives
\begin{equation}\label{e:sep-moments}
  \E Z^4\le C_B s^2(s^2+W^2),\qquad
  \E |Z|^3\le C_B s^2(s+W).
\end{equation}
Indeed $B\theta^2m\le1$, so the upper bound on
$\E[\cosh(\theta Z)-1]$ is at most $C B\theta^2m$.
The second estimate follows by Cauchy--Schwarz.

\paragraph{Zero bias under independent sums and bounded deletions.}
For centered $Z$ of positive variance $s^2$, write $Z^*$ for the
zero-bias law defined by $s^2\E g'(Z^*)=\E[Zg(Z)]$ and put
$\delta(Z)=d_1(Z,Z^*)$, where $d_1$ is the $1$-Wasserstein distance.
Give constants zero discrepancy. Choosing $g'(x)=|x|$ gives
$\E|Z^*|=\E|Z|^3/(2s^2)$, hence
$\delta(Z)\le C_B(s+W)$ by \eqref{e:sep-moments}.
For independent centered $Z_j$ with $u_j=\Var Z_j$,
\begin{equation}\label{e:sep-tensor}
 \delta\!\left(\sum_j Z_j\right)
 \le\sum_j\frac{u_j}{\sum_i u_i}\delta(Z_j).
\end{equation}
Indeed choose $j$ with the indicated probabilities and replace that term
using a coupling with its zero-bias version independent of the outside
sum. Conditioning on the latter verifies the defining identity.

After one deletion let $Z=S+R$ be the centered score before deletion,
where $S$ is the centered score after deletion and $|R|\le b_U$.
Write $s=\sd S$, $t=\sd Z$, $b=b_U$. Association and the triangle
inequality give $s\le t\le s+b$. If $s<W$, then
$\delta(Z)\le C_B(W+b)$. If $s\ge W$, we claim
\begin{equation}\label{e:sep-step}
 \delta(Z)\le \delta(S)+C_B b.
\end{equation}
For any $1$-Lipschitz $f$ subtract $f(0)$ and let
$g(x)=\int_0^x f(y)\,dy$. The derivative of $xg(x)$ has absolute
value at most $3x^2/2$, giving
$|\E[Zg(Z)-Sg(S)]|\le (3b/2)(s^2+t^2)$.
Also $|\E[Sg(S)]|\le \E|S|^3/2\le C_Bs^3$.
Consequently
\[
 |\E f(Z^*)-\E f(S^*)|
 \le \frac{3b(s^2+t^2)}{2t^2}
     + C_Bs\frac{t^2-s^2}{t^2}\le C_B b .
\]
Wasserstein duality and $d_1(Z,S)\le b$ prove \eqref{e:sep-step}.

At each terminal node $\delta(Z)\le C_B a$ since $s^2\le B a^2$.
The surviving child scores are independent: a clock meeting two
surviving children would give them an edge. Iterating
\eqref{e:sep-tensor} and \eqref{e:sep-step}, with the small-$s$ bound
above, gives $\delta(Z)\le C_B(a+A)$ on every node and on independent
sums of disjoint component scores. The unit coefficient of $\delta(S)$
is essential here. Goldstein's zero-bias Wasserstein bound
\cite[Theorem 1.1]{GoldsteinL1}, rescaled, gives
$d_1(Z,N(0,\Var Z))\le 2\delta(Z)$.

\paragraph{Concentration from two independent Gaussian approximations.}
Suppose $X$ has $d_1$ distance $e$ to a law with density at most $1/s_0$.
Partition the line into half-open bins of length $l>0$ with masses $p_j$.
Then
\begin{equation}\label{e:sep-collision}
 \sum_j p_j^2\le (4l+16e)/s_0 .
\end{equation}
For $p_j>4l/s_0$ the interval enlarged by $s_0p_j/8$ on each side
has reference mass at most $l/s_0+p_j/4\le p_j/2$. In any coupling,
at least $p_j/2$ of the mass arriving in this bin thus travels
$s_0p_j/8$ or more. The destination bins are disjoint. Summing the
transport costs, then adding the small bins, proves the estimate.
If $X_1,X_2$ are independent and both admit this comparison with
the same $s_0$ and error at most $e$, the sum has
\begin{equation}\label{e:sep-ac}
 Q(X_1+X_2,l)\le C(l+e)/s_0 .
\end{equation}
For a fixed interval of length $l$, let $q_j$ be the bin masses of
its left endpoint minus $X_2$. If the sum is in the interval, its
two corresponding bin indices differ by zero or one. Cauchy--Schwarz
and \eqref{e:sep-collision} give \eqref{e:sep-ac}. Length zero follows
by taking $l\downarrow0$.

\paragraph{Kolmogorov comparison.}
Set $m=m(\text{all vertices})$, $\sigma=\sqrt V$, and $K=32B$.
If $m\le K a^2$ then $V\le B K a^2$ and the claimed bound follows
by increasing $C_B$. Otherwise delete the separators of all nodes with
$m(U)>m/K$. These nodes are nonterminal and closed under ancestry.
Their combined weight $L$ satisfies
\[
 L\le \frac{K}{m}\sum_U b_U m(U)\le K A ,
\]
because each $h_i^2v_i$ is charged only along its own ancestral path.
The remaining independent components have variances at most
$Bm/K\le V/32$. Write $S$ for their centered sum and $s=\sd S$.
We have $|Z-S|\le L$ for $Z=Y-\E Y$. If $L>\sigma/4$ the bound
is again trivial; otherwise $s\ge 3\sigma/4$.

In the variance-weighted zero-bias replacement of one component of $S$,
the outside has variance at least $9V/16-V/32$. Take outside components
until their variance first reaches $V/8$. Their combined variance is
at most $V/8+V/32$, leaving at least $V/8$ in the other group.
Both groups have $d_1$ distance at most $C_B(a+A)$ to their matching
Gaussians by \eqref{e:sep-tensor} and the preceding Wasserstein bound.
Their densities of comparison are bounded by $C/\sigma$.
Conditioning only on the chosen component and its coupled replacement,
\eqref{e:sep-ac} bounds the crossing probability by
$C_B(|Z_j-Z_j^*|+a+A)/\sigma$. Average over optimal couplings and the
variance-weighted choice of $j$ to get
$\dK(S,S^*)\le C_B(a+A)/\sigma$.
The normal Stein estimate $\dK(S/s,\Nlaw)\le2\dK(S,S^*)$
is proved in Section~\ref{sec:remainder}. Finally sandwich the cdf of $Z$
between those of $S$ shifted by $\pm L$.
The Gaussian shifts and the scale change from $s$ to $\sigma$ cost
at most $C L/\sigma$, since $3\sigma/4\le s\le\sigma$ and
$\sup_x |x|e^{-x^2/2}<\infty$.

\paragraph{Graph parameters and exhaustion.}
Tree-depth $d$ supplies a rooted forest of height $d$ in which
every edge joins comparable vertices. Successively deleting roots
gives the claimed path budget. For treewidth $k$, take a tree
decomposition with bags of size at most $k+1$. Assign each retained
vertex mass $h_i^2v_i$ to one bag containing it. A centroid of this
weighted tree has mass at most $m(U)/2$ in each side after its removal
(move towards a heavier side until none exists). Delete the centroid
bag. The connected occurrence subtree of each surviving vertex is
entirely on one side, and each surviving edge is covered by a bag.
Each child component therefore has mass at most $m(U)/2$. Restrict the
tree decomposition to the child and repeat until its mass is at most
$W^2$. With $a=W$ the path budget is at most
$(k+1)W\lceil\log_2(\max(1,m/W^2))\rceil$.
Since $m\le V$, this proves the treewidth claim and its hypergraph
counterpart. For countably many species, it suffices that all finite
projections admit the same bounds on $a,A$ or graph width. Projection
preserves the retained indicators, turns each clock into its intersection
with the retained vertices, and cannot increase graph width.
$L^2$ convergence follows by domination by $W$ times the total Poisson
count. Passing to the continuous Gaussian comparison proves the assertion.

\section{A threshold-uniform CLT on every pair graph}\label{sec:moment-clt}

\begin{theorem}\label{t:allgraphs}
For arbitrary singleton and pair clocks and arbitrary positive integer
thresholds, put $L=\log(e+V/W^2)$. The Kolmogorov distance is at most
\[
 \min\!\left\{1,C\sqrt{\frac{\log(2+L)}{L}}\right\}.
\]
In particular $V/W^2\to\infty$ suffices for asymptotic normality,
without restrictions on rates, degrees or marginal probabilities.
For $V\ge W^2$, $U=(Y-\E Y)/\sqrt V$ and $G\sim\Nlaw$, every integer
$k\ge3$ satisfies
\begin{equation}\label{e:all-moments}
 |\E U^k-\E G^k|\le e^{Ck\log(k+1)}\,W/\sqrt V.
\end{equation}
\end{theorem}
The logarithmic rate gives convergence even in regimes where the threshold
envelope does not tend to zero. It leaves open the conjectured universal
Kolmogorov rate $CW/\sqrt V$. The proof uses cancellation among leaves
in fixed-order moments. It gives no uniform estimate of the separate switch
remainders.

\paragraph{Edge projections and two summation inequalities.}
Work on a finite graph and rescale to $W=1$. Write $Z=Y-\E Y$ and
$m=\sum_i\E X_i^2\le V$, and assume $V\ge1$.
An absent edge can be given a deterministic zero clock.
For any centered vertex function $F_i$ and a set $D$ of incident
edges, let $P_D F_i$ be its orthogonal product-space projection onto
the functions of those edges which integrate to zero in every argument.
Explicitly it is $\sum_{E\subseteq D}(-1)^{|D|-|E|}\E[F_i\mid E]$,
where conditioning on $E$ reveals just those clocks. Distinct $D$ have
orthogonal projections. In particular $\sum_D\|P_D F_i\|_2^2\le\E F_i^2$
when the sum ranges over nonempty sets of pair edges. A singleton clock
at $i$ is integrated out when only these projections are used.

We use two forms of H\"older's inequality. For expectations of products
of functions of independent edge clocks, each used by two functions, the
product is bounded in absolute mean by the product of the $L^2$ norms
(Finner's inequality). For sums over vertex labels, suppose each label
appears in at least two nonnegative factors. The sum of their product
is at most the product of their counting-measure $\ell^2$ norms over
their respective arguments. Indeed, for a label appearing $p\ge2$ times
apply H\"older in that label with exponent $p$, then use
$\|u\|_{\ell^p}\le\|u\|_{\ell^2}$. Successively summing the remaining
labels gives the full norms. This second argument uses counting measure.

\paragraph{Moment expansion.}
In an ordered term of $Z^k$, group equal vertex labels. This gives a set
partition of the $k$ positions into $t$ distinct vertex positions of
multiplicities $q_1,\ldots,q_t$. At position $a$, split
$X_i^{q_a}=\mu_{i,a}+F_{i,a}$ into its mean and centered part.
If $q_a=1$ the mean vanishes. For $q_a\ge2$,
$|\mu_{i,a}|\le\E X_i^2$; in all cases $\|F_{i,a}\|_\infty\le2$ and
$\E F_{i,a}^2\le\E X_i^2$, since $|X_i|\le1$.
After choosing the mean positions, condition the remaining factors
on all pair clocks between their distinct labels. Their private residual
clocks are disjoint. Expanding each conditional expectation into
projections gives terms indexed by simple graphs $H$ on the centered
positions, of minimum degree at least one. In fact any edge used by just
one endpoint integrates to zero. Each surviving term is the expectation
of the product of $P_{D_a}F_{i_a,a}$, where $D_a$ consists of the
edges of $H$ at $a$. The mean positions contribute isolated scalar
factors. Every choice of used edges occurs once.

For fixed partition, mean positions and $H$, we must sum over injective
vertex labels. Assign each graph vertex an independent uniform color in
$\{1,\ldots,t\}$ and restrict position $a$ to its own color $a$.
The unrestricted injective sum is $t^t$ times the expected restricted
sum. At fixed colors label choices for different positions are disjoint.
The restricted sum factors over the connected components, because the
projections in different components use disjoint clocks. The following
bounds hold for every fixed coloring.

\paragraph{A connected component on $d\ge3$ centered positions.}
Suppose first every degree is at least two. Apply the expectation
inequality above. Each resulting factor is the $L^2$ norm of a projection
as a function of its center label and its neighbor labels. Its squared
counting norm is at most $m$. Indeed with the center fixed, the neighbors'
distinct prescribed colors specify each unordered edge set at most once,
so Bessel's inequality applies. Bound one factor pointwise by $2$.
Every label still occurs in at least two of the remaining factors:
the removed center has at least two neighbors, and each other label
had at least three occurrences. Counting-measure H\"older now bounds
the component sum by $2m^{(d-1)/2}$.

If there is a leaf, choose a vertex $a$ adjacent to one and let $J$ be
the set of its leaf neighbors, of size $l\ge1$. For fixed center label
$i$ and $p\in J$ form
\[
 T_{ip}=\sum_{j\ {\rm of\ color}\ p}P_{\{ij\}}F_{j,p},\qquad
 e_{ip}=\E T_{ip}^2=\sum_{j\ {\rm of\ color}\ p}\|P_{\{ij\}}F_{j,p}\|_2^2 .
\]
The summands for fixed $i$ are centered functions of independent edges.
The $T_{ip}$ are independent over $p$, and $\sum_i e_{ip}\le m$ by
Bessel at each leaf label $j$.
For fixed labels of the remaining neighbors of $a$, denote their edge
set at $i$ by $D$. Sum all leaf labels and integrate their edges
\emph{before} taking absolute values. The resulting center factor is
\[
 P_D\!\left(F_{i,a}\prod_{p\in J}T_{ip}\right),
\]
where $P_\varnothing$ means expectation. To check this, expand the
$T_{ip}$. For fixed leaf labels their factors are centered, so only the
part of $F_{i,a}$ containing every selected leaf edge survives their
integration. Projecting onto exactly $D$ selects precisely the
original center projection on $D$ together with the leaf edges.
All other component factors are independent of those leaf edges.

If at least two positions remain after the leaves are removed, then
$D\ne\varnothing$. The squared counting norm of this effective
center factor's $L^2$ norm is bounded by
\[
 \sum_i \E\!\left[F_{i,a}^2\prod_{p\in J}T_{ip}^2\right]
 \le4\sum_i\prod_{p\in J}e_{ip}\le4m^l.
\]
Here Bessel handles all the remaining neighbor choices at fixed $i$.
The residual graph is connected, so every label occurs in at least
two factors, counting its own. The two H\"older inequalities now give
$2m^{l/2}m^{(d-l-1)/2}=2m^{(d-1)/2}$.
If only the center remains, $l=d-1\ge2$ and the signed sum is bounded
by $2\sum_i\prod_{p\in J}\sqrt{e_{ip}}\le2m^{l/2}$.
The last inequality is H\"older with exponent $l$ and
$\|u\|_{\ell^l}\le\|u\|_{\ell^2}$.
This treats every connected graph on at least three positions.

\paragraph{Summing edge choices at fixed colors.}
We need an order bound below the number $2^{\binom d2}$ of graphs.
For a centered position $p$ and a subset $T$ of the other positions in
its component, define $A_{p,T}$ as the counting $\ell^2$ norm of its
projection norm over the center label and the neighbor labels of colors
in $T$. The empty projection of a centered factor is zero. Bessel gives
\[
  \sum_T A_{p,T}^2\le m.
\]
Indeed, at fixed center label the tuple of labeled neighbors and its
color set $T$ are both determined by the unordered edge set in the
projection. Thus summing also over $T$ incurs no multiplicity.

If every degree is at least two, fix a position $a$. Before applying
Bessel at the other positions the bound is $2\prod_{p\ne a}A_{p,N_H(p)}$. Sum these nonnegative bounds over graphs using a binary
flag for each possible edge. Enlarge the sum to all flag choices.
Each flag appears in the two endpoint factors except the flags incident
to $a$, which appear only once. Insert a factor identically one on those
$d-1$ flags. Counting-measure H\"older on the flags and the preceding
Bessel sum bound this entire class by $2^{1+(d-1)/2}m^{(d-1)/2}$.

In the leaf case, group graphs by the chosen center $a$ and its set $J$
of leaf neighbors, breaking ties by position. The signed leaf sum for
each graph has already been taken. For fixed $a,J$, the random function
$F_{i,a}\prod_{p\in J}T_{ip}$ being projected does not depend on the
remaining edges of the diagram. Consequently the squared counting norms
of its effective center projections sum to at most $4m^l$ \emph{over
all remaining neighbor-color subsets}, by the same Bessel argument.
For $d-l\ge2$ sum over all flags in the residual graph. Each flag occurs
in two factors, including the effective center factor when incident to
$a$. The flag sum costs at most $2m^{(d-1)/2}$ for this $a,J$.
When just $a$ remains the star bound already covers its diagram.
There are at most $d2^d$ center and leaf-set choices. Altogether the
sum of the absolute values of the signed component sums on $d\ge3$
fixed positions is at most $C^d d\,m^{(d-1)/2}$.

\paragraph{Pairings and repeated labels.}
Each isolated mean costs at most $m$ and has multiplicity at least two.
A component of two centered positions costs at most $m$ by the
expectation and counting inequalities on its one edge and Bessel at
each endpoint. Thus for a component occupying $b$ original positions
the bound after summing its edge choices is $C^b b V^{b/2}$,
improving to $C^b b V^{(b-1)/2}$ whenever $b\ge3$. Choose the
partition into connected components before summing their edge choices.
All terms with such a component together cost at most
$e^{Ck\log(k+1)}V^{(k-1)/2}$. The partitions into distinct labels
and into components each have at most $k^k$ choices, the mean positions
at most $2^k$, and the coloring factor is at most $k^k$. The product
of the component prefactors is at most $C^k k^k$.

The remaining terms consist entirely of components of occurrence size
two, and can now be summed without coloring. An isolated mean with
multiplicity two gives $\E X_i^2$, and a pair of distinct positions of
multiplicity one gives $\Cov(X_i,X_j)$ on its single edge (zero on
a nonedge). Consequently these terms sum exactly over pairings of
the original positions with no vertex label shared by different
pairs. The full pairing sum, allowing cross-pair label coincidences,
is $\E G^k V^{k/2}$. Its terms are nonnegative by association.
For any specified collision of two positions belonging to different
pairs, summing all labels costs
\[
 V^{k/2-2}\sum_i \Cov(X_i,Z)^2\le 2 V^{k/2-1}.
\]
Indeed the read-two variance bound
$\Var(\sum_i c_i X_i)\le2\sum_i c_i^2\E X_i^2$
holds for all real coefficients by H\"older and comparison of the
quadratic MGF coefficients. Omitting zero-variance terms, Cauchy--Schwarz with
$c_i=\Cov(X_i,Z)/\E X_i^2$ gives
$\sum_i\Cov(X_i,Z)^2/\E X_i^2\le2V$, and $\E X_i^2\le1$.
There are at most $k^2$ collision choices per pairing.
This proves \eqref{e:all-moments}, including odd orders with empty
pairing sum.

\paragraph{From moment control to Kolmogorov distance.}
Put $\delta=1/\sqrt V\le1$. Read-two H\"older and the bounded-summand
Taylor bound used in \eqref{e:sep-moments} give
$\log\E e^{\theta U}\le C\theta^2$ for
$|\theta|\le1/(2\delta)$. Chernoff's inequality on both sides gives
$\Prb(|U|>x)\le2\exp[-c\min(x^2,x/\delta)]$. Integrating
$k x^{k-1}$ against this bound (or integrating the two exponential
tails separately) yields
$\|U\|_k\le C(\sqrt k+\delta k)$; also $\|G\|_k\le C\sqrt k$.

For sufficiently small $\delta$, take the integer
$k=\lfloor c_0 x/\log(2+x)\rfloor\ge4$ with
$x=\log(1/\delta)$, and $T=c_1\sqrt k\ge1$. Fixed small numerical $c_0,c_1$ suffice below.
Taylor expansion of both characteristic functions through order $k-1$
and $k!\ge(k/e)^k$ bound the sum of the two Taylor remainders by
$2^{1-k}(|t|/T)^k$ for $|t|\le T$, since $\delta\sqrt k\le1$.
The constant, linear and quadratic coefficients agree. By
\eqref{e:all-moments}, the integral over $(0,T]$ of the absolute
polynomial difference divided by $t$ is at most
$\delta e^{C k\log(k+1)}\sum_{j=3}^{k-1}T^j/(j!j)
\le\delta e^{C k\log(k+1)+T}\le\sqrt\delta$ after reducing $c_0$.
Esseen's smoothing inequality now gives error
$C(\sqrt\delta+2^{-k}/k+1/T)$.
Enlarge $C$ for the remaining bounded range of $V$, and undo the
weight normalization. For countably many species, finite projections
converge in every fixed $L^k$ by domination by $W$ times the total
Poisson count. The moment estimates before standardization hold with
$e^{Ck\log(k+1)}\max(1,V)^{(k-1)/2}$ even for $V<1$ in units $W=1$:
replace each component variance bound by $\max(1,V)$ throughout.
Thus exhaustion includes the boundary $V=W^2$. The continuous normal
comparison gives the Kolmogorov assertion.

\begin{cor}[Signed Poissonized scores]\label{c:signed-moments}
In the singleton and pair Poisson model let
$Y=\sum_i h_i\ind_{\{N_i\in E_i\}}$, with
$E_i\subseteq\{1,2,\ldots\}$ and real $h_i$. Assume the total absolute
weight on every batch is at most $W$ and
$m=\sum_i\Var(h_i\ind_{\{N_i\in E_i\}})\le K\Var Y$, with $\Var Y>0$.
Then the Kolmogorov and fixed-order moment bounds of
Theorem~\ref{t:allgraphs} hold with constants depending only on $K$.
This includes counts of species observed exactly $r\ge1$ times.

More generally the same bounds hold for a sum of centered local scores
$X_i$ of oscillation at most $W$, when each independent input is used
by at most two scores and $m=\sum_i\Var X_i\le K V$. For countably
many scores assume $m<\infty$ and define their sum by $L^2$ exhaustion.
\end{cor}
\begin{proof}
Group all inputs shared by a given pair into one vector coordinate and
all inputs used by just one score into its singleton coordinate.
For centered scores $X_i$ write $m_i=\Var X_i$,
$g_{ij}=\|P_{\{ij\}}X_i\|_2$ for $j\ne i$, and
$c_{ij}=\Cov(X_i,X_j)$. Independence of clocks gives
$|c_{ij}|\le g_{ij}g_{ji}$ off the diagonal. Bessel gives
$\sum_{j\ne i}g_{ij}^2\le m_i$. Hence $\sum_{ij}|c_{ij}|\le2m$.
For $r_i'=\sum_j |c_{ij}|$, rowwise Cauchy--Schwarz yields
\[
 \sum_i (r_i')^2
 \le2\sum_i m_i^2+2\sum_i m_i\sum_{j\ne i}g_{ji}^2\le4W^2m.
\]
Thus in absolute value the cost for a specified collision across
distinct pairs in an even moment of order $k\ge4$ is bounded by
$4W^2m(2m)^{k/2-2}$. The unrestricted signed Wick sum is still
$\E G^k V^{k/2}$. All other diagram estimates above used $m$
before substituting $m\le V$, and the real MGF comparison uses only
the bounded scores and the read-two inequality. Using $m\le KV$
throughout changes constants as asserted. For finite projections
$|Y|$ and every partial score are dominated by $W$ times the total
Poisson count. Consequently $V$ is the limit of the finite variances,
and every sufficiently large projection has variance ratio at most
$2K$. For general bounded local scores the centered tails of every
finite exhaustion have variance at most twice their diagonal variance
sum by the read-two bound. Their real log MGFs on $|\theta|\le1/(2W)$
are at most $C\theta^2$ times that same sum. Adding the bounds for both
signs and expanding $\cosh$ yields convergence in each fixed even moment
as the tail variance sum tends to zero. This justifies the countable
limit for general scores as well.
\end{proof}

\begin{cor}[Several times and thresholds]\label{c:joint-pair}
Fix $d$ and consider a triangular array of pair and singleton models.
In each row let $Y_a$, $1\le a\le d$, be nonnegatively weighted
higher-coverage scores on the same clocks, at deterministic times with
arbitrary positive integer thresholds. The weights and thresholds may
depend on $a$, the vertex and the row. Write $W_a$ for the corresponding
batch weight bound and $s_a^2=\Var Y_a>0$. If $\max_a W_a/s_a\to0$
and the correlation matrices of the scores converge to $\Sigma$, then
\[
 \big((Y_a-\E Y_a)/s_a\big)_{a=1}^d
       \ \Longrightarrow\ \mathcal N_d(0,\Sigma).
\]
The same conclusion holds conditionally along deterministic arrays of
terminal batch-type records, using one independent uniform time per
indexed occurrence and the conditional means, variances and correlations.
Either limiting covariance may be singular.
\end{cor}
\begin{proof}
On the finite time grid, all increments from one batch type can be grouped
as one independent coordinate. For the conditional model group the uniform
marks of that type instead. Each such coordinate is read by at most two
vertex functions. Within each marginal score the indicators are positively
associated: they are increasing functions of independent Poisson increments,
or of the reflected independent marks $1-U_e$ in a fixed record.

For a fixed real coefficient vector $c$, write its linear combination
of standardized scores as $\sum_i F_i$ by collecting the centered terms
at each vertex. Write $X_{ia}$ for vertex $i$'s centered contribution to
$Y_a$. Each $F_i$ has oscillation at most $b=\sum_a |c_a| W_a/s_a\to0$.
Minkowski's inequality on the vertex index and probability space gives
\[
 \Big(\sum_i\Var F_i\Big)^{1/2}
 \le\sum_a \frac{|c_a|}{s_a}\Big(\sum_i\E X_{ia}^2\Big)^{1/2}
 \le \sum_a |c_a|
\]
by association for each $a$. The actual variance of the combination
tends to $v=c^\top\Sigma c$. If $v>0$, the bounded-score argument of
Corollary~\ref{c:signed-moments} applies with range $b$, and the ratio
of summed marginal variances to actual variance stays bounded. This
gives convergence to $N(0,v)$. If $v=0$, the combination converges to
zero in $L^2$. Cram\'er--Wold finishes the proof. The Poisson model has
$L^p$ exhaustion for each fixed row by domination by a multiple of the
number of arrivals by the latest time; a finite terminal record touches
only finitely many species.
\end{proof}
Here the components of the limiting vector are aggregate scores and the
number of species can grow. Conditioning also on a fixed number of
retained occurrences destroys the independent type coordinates used
in this proof. The fixed-species permutation-prefix bridge has a
different normalization and proof.

\section{The general coupling remainder}\label{sec:remainder}
Choose the upper or lower endpoint of the $i$th coupling by an independent coin
with probabilities $p_i,1-p_i$. Denote the chosen environment by $\widehat\eta_i$
and its count by $\widehat Y_i$. Before weighting by $D_i$, both have the original law.
For any $f$ with Lipschitz derivative, \eqref{e:identity} gives
\begin{align}
 \Cov(Y,f(Y))-V\E f'(Y)
 &=\sum_i h_i v_i\Cov(D_i,f'(\widehat Y_i))+\mathcal R_f,\notag\\
 |\mathcal R_f|&\le3WV\operatorname{Lip}(f').\label{e:gap}
\end{align}
Indeed $f(Y_i^+)-f(Y_i^-)$ integrates $f'$ over that interval, and replacing the
integrand by its value at an endpoint costs at most $D_i^2\operatorname{Lip}(f')$.
For Kolmogorov tests the step in the Stein derivative also introduces an interval-crossing
term weighted by $D_i$. The exact unweighted crossing identity
\[
 \sum_i h_i v_i\Prb(Y_i^-\le x<Y_i^+)=\Cov(Y,\ind_{\{Y>x\}})\le\sqrt V/2
\]
does not supply this length-weighted estimate.

\paragraph{An explicit sufficient criterion for Kolmogorov distance.}
Set $\alpha_i=h_iv_i$, and define the two functions
\[
 B(t)=\sum_i\alpha_i\Cov(D_i,\ind_{\{\widehat Y_i\le t\}}),\qquad
 J(t)=\sum_i\alpha_i\E[D_i\ind_{\{Y_i^-\le t<Y_i^+\}}].
\]
Then
\begin{equation}\label{e:criterion}
 \dK((Y-\E Y)/\sqrt V,\Nlaw)\le \frac{2}{V}
                  (\|B\|_\infty+\|J\|_\infty),\qquad
 \int_{\mathbb R}J(t)\,dt\le3WV .
\end{equation}
To prove this, weight the $i$th coupling by $\alpha_iD_i/V$ and sum over $i$;
the resulting measure has total mass one. Sample the anchored endpoint and a uniform
point on the interval in this measure. The endpoint has cdf $F_Y+B/V$. The cdf
$F_*$ of the uniform point differs from the endpoint cdf at $t$ by at most $J(t)/V$.
By \eqref{e:identity} this point has the zero-bias law translated back to mean
coordinate $\E Y$: writing it $Y^*$, one has $\Cov(Y,f(Y))=V\E f'(Y^*)$.
For the standardized normal Stein solution the total variation of $f'_x$ is at
most two. Indeed $u f_x(u)$ increases continuously from $-(1-\Phi(x))$ to $\Phi(x)$:
on $u\le x$ it equals $(1-\Phi(x))[-1+\int_0^\infty t e^{ut-t^2/2}\,dt]$,
and on $u\ge x$ it equals $\Phi(x)[1-\int_0^\infty t e^{-ut-t^2/2}\,dt]$.
The additional step in $f'_x$ has variation one. Integration against the cdf
difference thus gives $\dK((Y-\E Y)/\sqrt V,\Nlaw)\le2\|F_Y-F_*\|_\infty$.
The integral identity $\int J=\sum_i\alpha_i\E D_i^2$ and Theorem~\ref{t:cost}
finish \eqref{e:criterion}.
In particular the two concrete bounds $\|B\|_\infty,\|J\|_\infty\le CW\sqrt V$
would suffice. Splitting at a length $l>0$ gives the weaker estimate
$J(t)\le l\sqrt V/2+3WV/l$ from the two crossing estimates above; optimizing gives
$\|J\|_\infty/V\le\sqrt{6W/\sqrt V}$.

\paragraph{Cancellation in the signed remainder.}
Write $a_i=Y_i^-$, $d_i=D_i$, $q_i=1-p_i$ and $\mu=\E Y$. The signed crossing
correction and the endpoint covariance combine into a quantity determined by the law of $Y$:
\begin{align*}
 R(t)&=B(t)+\sum_i\alpha_i\E\big[(t-a_i-q_i d_i)
                  \ind_{\{a_i\le t<a_i+d_i\}}\big]\\
     &=V\big(F_*(t)-F_Y(t)\big)
       =\E[(\mu-Y)(t-Y)_+]-VF_Y(t).
\end{align*}
Indeed the length of $[a_i,a_i+d_i]$ below $t$, minus $d_i$ times the
conditional probability that the anchored endpoint is at most $t$, equals
the integrand in the first line. Displacement weighting gives the cdf
identity even at atoms. Applying the zero-bias identity to $(t-y)_+$ gives
the last equality since the uniform point on each positive-length interval
has no atom. Thus the Stein bound above gives
$\dK((Y-\mu)/\sqrt V,\Nlaw)\le 2\|R\|_\infty/V$.
The optimal order would follow from $\|R\|_\infty\le CW\sqrt V$.
The \href{https://github.com/long-mathematics/bounded-batch-discovery/blob/main/extensions/signed_zero_bias_remainder.md}{companion calculation}
constructs scalar couplings of binomial conditional totals with the same marginals
and quadratic cost below $5WV/4$, for which both $\|B\|_\infty/(W\sqrt V)$
and $\|J\|_\infty/(W\sqrt V)$ diverge. The construction preserves the signed sum
and changes the coordinatewise incidence structure. The bound on $R$ for
arbitrary pair graphs remains open.

\begin{prop}[A fluctuation obstruction for the direct switch]\label{p:obstruct}
Write $M(\eta)=\sum_i h_i v_i\E[D_i\mid\widehat\eta_i=\eta]$ under the
original clock law. Then $\E M=V$, but even for unit-weight pairs
$\Var(\E[M\mid Y])/(W^2 V)$ can grow at least as a constant times $\sqrt r$.
For real nonnegative weights the universal bound
$\E|\E[M\mid Y]-V|\le CW\sqrt V$ also fails for this switch.
\end{prop}
\begin{proof}
Use $m=r^4$ threshold-one leaves, one hub of threshold $r$, and pair clock
mean $a=r/m$ at every leaf. The occupied leaf count has law
$\operatorname{Bin}(m,1-e^{-a})$, and the additional hub is bounded, so $V\sim r$.
Let $E$ be the event of $r-1$ arrivals to distinct leaves. The probability of any
repeat is at most $ma^2/2=1/(2r^2)$. With no repeat, $Y=r-1$ occurs precisely on
$E$, hence $\Prb(Y=r-1)\sim(2\pi r)^{-1/2}$ and $\Prb(E\mid Y=r-1)\to1$.
On $E$ each absent leaf is the lower endpoint of its conditional switch. The
upper endpoint necessarily activates that leaf and the hub, so $D_i=2$.
Positivity gives $M\ge2(m-r+1)(1-e^{-a})e^{-a}=(2-o(1))r$ on $E$.
This atom gives $\Var(\E[M\mid Y])\ge(1-o(1))r^{3/2}/\sqrt{2\pi}$.

For the last assertion take $k$ independent copies of the star at fixed $r$, scaling
all weights in copy $b$ by $c_b=1+t^b$ for a fixed transcendental $0<t<1$.
The weights $c_b$ are linearly independent over the rationals, so the real count
$\sum_b c_bY_b$ determines all the integer counts $Y_b$. The new conditional
mass minus its mean is $\sum_b c_b^2(\E[M_b\mid Y_b]-V)$ with independent terms.
The new variance is $V\sum_b c_b^2$ and the batch bound is at most four. At fixed $r$
these terms are bounded uniformly in $b$; as $k\to\infty$, the CLT and bounded
normalized second moments give mean absolute deviation asymptotic to $\sqrt{2/\pi}$
times the standard deviation of this sum. The ratio to the new $W\sqrt{\Var(Y_{\rm total})}$
is at least a constant times $r^{1/4}$ for large $r$ and then large $k$.
Theorem~\ref{t:block} applies throughout this construction.
\end{proof}
Thus taking an absolute value on the conditional-mass fluctuation loses information
even in a class with the optimal normal approximation. For unrestricted pair graphs,
the unresolved estimates concern the \emph{signed} covariance in \eqref{e:gap}
tested against the normal Stein solution and its length-weighted crossing error.


\small
\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}
\bibitem{previous} \emph{An optimal variance rate for Poissonized higher coverage},
\href{https://github.com/long-mathematics/bounded-batch-discovery/blob/main/papers/higher_coverage.pdf}{companion research note}, November 27, 2026. See also the
\href{https://github.com/long-mathematics/bounded-batch-discovery}{bounded-batch-discovery}
manuscripts for the Poissonized model, first-discovery bound, and threshold envelope.
\bibitem{Finner} H. Finner, \emph{A generalization of H\"older's inequality and some
probability inequalities}, Ann. Probab. 20 (1992), 1893--1901.
\href{https://doi.org/10.1214/aop/1176989534}{Article}.
\bibitem{GoldsteinL1} L. Goldstein, \emph{$L^1$ bounds in normal approximation},
Ann. Probab. 35 (2007), 1888--1930.
\href{https://doi.org/10.1214/009117906000001123}{Article}.
\bibitem{BC} S. G. Bobkov and G. P. Chistyakov, \emph{On concentration functions of random
variables}, J. Theor. Probab. 28 (2015), 976--988, equations (1.2)--(1.3).
\href{https://www-users.cse.umn.edu/~bobko001/papers/2015_JOTP_BC_Conc.functions.authors.03.07.2013.pdf}{Article}.
\bibitem{MR} A. L. Miroshnikov and B. A. Rogozin, \emph{Inequalities for concentration
functions}, Theory Probab. Appl. 25 (1980), 176--180.
\end{thebibliography}
\end{document}